\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[dvipsnames]{xcolor}
\PassOptionsToPackage{hyphens}{url}
\usepackage{hyperref}
\definecolor{darkblue}{rgb}{0,0,0.7}
\hypersetup{colorlinks=true,citecolor=darkblue,linkcolor=darkblue,urlcolor=darkblue,
 pdftitle={A stretched Kostka polynomial with a negative linear coefficient},
 pdfauthor={Zachary Slonim}}
\newcommand{\defn}[1]{\emph{\textcolor{darkblue}{#1}}}
\newcommand{\Zhat}{Z_{\widehat i,\widehat j}}
\newcommand{\coef}{\mathcal C}
\newtheorem*{theorem}{Theorem}

\title[A stretched Kostka polynomial with a negative linear coefficient]
      {A stretched Kostka polynomial\\ with a negative linear coefficient}
\author[Zachary Slonim]{Zachary Slonim$^\star$}
\date{December 22, 2026}
\thanks{\thinspace $^\star$Department of Mathematics, UCLA, Los Angeles, CA 90095, USA.
 Email: \texttt{zachslonim@math.ucla.edu}}

\begin{document}
\maketitle

For partitions $\lambda,\mu$ of the same size, the \defn{Kostka number}
$K_{\lambda,\mu}$ counts semistandard Young tableaux of shape $\lambda$ and
content $\mu$. For $t\ge1$ put $t\lambda\coloneqq(t\lambda_1,t\lambda_2,\ldots)$.
King, Tollu and Toumazet conjectured that the \defn{stretched Kostka polynomial}
$P_{\lambda,\mu}(t)\coloneqq K_{t\lambda,t\mu}$ has nonnegative
coefficients~\cite{KTT04,McA08}.

Xin~\cite[Thm.~1]{Xin26} gave counterexamples to the analogous conjecture
for stretched Littlewood--Richardson polynomials. In one example, a large
power of a two-row Schur function gives rise to an alternating binomial
sum. We use two blocks of equal parts in $\mu$ to obtain two such sums.

\begin{theorem}
Let
\[
 \lambda\coloneqq(258,257,129^{508},1),\qquad
 \mu\coloneqq(130^{256},128^{256}),
\]
where exponents denote multiplicities. Then $P(t)\coloneqq P_{\lambda,\mu}(t)$
has degree $1527$ and
\[
                 -1083.54<[t]P(t)=P'(0)<-1083.53.
\]
\end{theorem}

\begin{proof}
Put $m\coloneqq256$, $S\coloneqq128$, $L\coloneqq129$ and $N\coloneqq2m$.
Both partitions have size $NL=66\,048$. Padding $\lambda$ with a zero and
subtracting $L$ from each part of both partitions gives
\[
 \eta\coloneqq\lambda-L\mathbf 1=(L,S,0^{N-4},-S,-L),\qquad
 \gamma\coloneqq\mu-L\mathbf 1=(1^m,(-1)^m).
\]
The first $i$ entries of $\eta-\gamma$ sum to $128$ for $i=1,N-1$ and
$m+1-\min(i,N-i)$ for $2\le i\le N-2$. Thus $\lambda$ strictly dominates
$\mu$, so $P(1)>0$ and McAllister's formula~\cite[Thm.~1.1]{McA08} gives
$\deg P=\binom{511}{2}-\binom{508}{2}=1527$.

The four nonzero entries of $\eta$ allow us to use four auxiliary variables.
Let $Z\coloneqq(Z_1,\ldots,Z_N)$, $X\coloneqq(X_1,X_2)$ and
$Y\coloneqq(Y_1,Y_2)$. Put $A\coloneqq Lt$, $B\coloneqq St$ and
$\coef\coloneqq[X_1^A X_2^B Y_1^A Y_2^B]$. We claim that
\begin{equation}\label{eq:character}
 \frac{s_{t\lambda}(Z)}{(Z_1\cdots Z_N)^{Lt}}
 =\coef\,
 \frac{(1-X_2/X_1)(1-Y_2/Y_1)\prod_{a,b=1}^2(1-X_aY_b)}
 {\prod_{i=1}^N\prod_{a=1}^2(1-X_aZ_i)(1-Y_a/Z_i)}.
\end{equation}
We expand the reciprocal factors in $X,Y$. The coefficient of $Z^{t\gamma}$
on the left is $P(t)$.

To prove~\eqref{eq:character}, use the partial fraction expansion
\[
 \frac{(1-X_1z)(1-X_2z)}{\prod_i(1-z/Z_i)}
 =\sum_i\frac{D_i}{1-z/Z_i},\qquad
 D_i\coloneqq\frac{(1-X_1Z_i)(1-X_2Z_i)}{\prod_{h\ne i}(1-Z_i/Z_h)}.
\]
Applying this with $z=Y_1,Y_2$ gives
$\sum_{i\ne j}D_iD_jZ_i^{-A}Z_j^{-B}(1-Z_j/Z_i)$ for the
$Y$-coefficient of the factors involving $Y$. The numerators of $D_i,D_j$
cancel the $X$-factors indexed by $i,j$. By Jacobi--Trudi the remaining
$X$-coefficient is $s_{(A,B)}(\Zhat)$, with $Z_i,Z_j$ omitted. Thus the
right side of~\eqref{eq:character} is
\[
 \sum_{i\ne j}
 \frac{Z_i^{-A}Z_j^{-B}s_{(A,B)}(\Zhat)}
 {(1-Z_i/Z_j)\prod_{h\ne i,j}(1-Z_i/Z_h)(1-Z_j/Z_h)}.
\]
This is the expansion of $\det(Z_i^{t\eta_j+N-j})/\det(Z_i^{N-j})$
along the last two columns of the numerator. Choosing rows $i,j$ for the
last and penultimate columns gives $Z_i^{-A}Z_j^{1-B}$. The remaining
minor is the alternant for $(A,B)$ in $\Zhat$ times $\prod_{h\ne i,j}Z_h^2$.
Dividing by the Vandermonde gives the summand above, proving
\eqref{eq:character} by the bialternant formula.

\newpage
We now extract $[Z^{t\gamma}]$ on the right of~\eqref{eq:character}.
Put $u\coloneqq X_2/X_1$, $v\coloneqq Y_2/Y_1$ and $w\coloneqq X_1Y_1$.
Writing $h_q$ for the complete homogeneous symmetric function of degree $q$,
we have
\begin{align*}
 [Z_i^t]\prod_{a=1}^2\frac{1}{(1-X_aZ_i)(1-Y_a/Z_i)}
 &=\sum_{q\ge0}h_{q+t}(X)h_q(Y)\\
 &=\frac{X_1^t}{1-u}
 \left(\frac{1}{\prod_b(1-X_1Y_b)}
 -\frac{u^{t+1}}{\prod_b(1-X_2Y_b)}\right),
\end{align*}
where the second equality follows from
$h_q(X)=X_1^q(1-u^{q+1})/(1-u)$. Interchanging $X$ and $Y$ gives
the corresponding formula for $[Z_i^{-t}]$.

Choose the second term in parentheses $j$ times among the first $m$
factors and $k$ times among the last $m$. The monomial sought is
$w^{(L+S)t}u^{St}v^{St}$. Since $L+S=m+1$, removing the common
factor $w^{mt}$ leaves $w^t u^{St}v^{St}$. The factors
$u^{j(t+1)}v^{k(t+1)}$ force $j,k<S$. Put
$d\coloneqq m-2$ and $W_j\coloneqq(-1)^j\binom mj$. Collecting terms gives
\begin{equation}\label{eq:sum}
 P(t)=\sum_{j,k=0}^{S-1}W_jW_k
 [w^t u^{(S-j)t-j}v^{(S-k)t-k}]\,
 \frac{F_{jk}(u,v,w)}{(1-u)^{d+1}(1-v)^{d+1}},
\end{equation}
where
\[
 F_{jk}(u,v,w)\coloneqq\frac{1}{
 (1-w)^{2m-j-k-1}(1-wu)^{m+j-k-1}
 (1-wv)^{m-j+k-1}(1-wuv)^{j+k-1}}.
\]
For instance, the exponent of $1-w$ is $(m-j)+(m-k)-1$, with the
subtraction coming from the numerator in~\eqref{eq:character}.
When $j=k=0$, the factor $1-wuv$ is in the numerator of $F_{00}$.

Every monomial in $[w^t]F_{jk}$ has degree at most $t$ in each of
$u$ and $v$, since each of $w,wu,wv,wuv$ contains at most one copy
of each variable. We reverse both exponents to obtain binomial coefficients
with nonnegative upper indices. For fixed $j,k,t$ and $0\le p,q\le t$, put
\[
 G_{jk}(u,v,w)\coloneqq F_{jk}(u^{-1},v^{-1},wuv),\qquad
 f_{pq}\coloneqq[w^tu^pv^q]G_{jk}=[w^tu^{t-p}v^{t-q}]F_{jk}.
\]
Put $r\coloneqq S-1$ and $U_j(t)\coloneqq d-j+(r-j)t$. For each $p,q$, the factor
multiplying $f_{pq}$ in the coefficient extraction in~\eqref{eq:sum} is
\[
                  \binom{U_j(t)+p}{d}\binom{U_k(t)+q}{d}.
\]
Indeed, the required exponent of $u$ in $(1-u)^{-d-1}$ is
$(r-j)t-j+p\ge-j\ge-d$. When this exponent is negative, the first
binomial vanishes. The same argument applies to $v$.

By Vandermonde's identity,
\[
 \binom{U_j(t)+p}{d}=\sum_{a=0}^d\binom{U_j(t)}{d-a}\binom pa .
\]
The factors $\binom pa$ and $\binom qb$ can be summed against $f_{pq}$ by
the binomial theorem. Indeed,
\[
 \sum_{p,q=0}^t f_{pq}\binom pa\binom qb
 =[x^ay^b]\sum_{p,q=0}^t f_{pq}(1+x)^p(1+y)^q
 =[w^tx^ay^b]G_{jk}(1+x,1+y,w).
\]
Applying Vandermonde's identity to both factors in~\eqref{eq:sum} therefore gives
\begin{equation}\label{eq:moment}
 P(t)=\sum_{j,k=0}^{S-1}W_jW_k\sum_{a,b=0}^{d}
 \binom{U_j(t)}{d-a}\binom{U_k(t)}{d-b}
 [w^tx^ay^b]G_{jk}(1+x,1+y,w).
\end{equation}

\newpage
To evaluate the coefficient in~\eqref{eq:moment}, let $g\coloneqq4m-4$,
$\alpha_j\coloneqq3m-2j-2$ and $\rho\coloneqq w/(1-w)$. Put
\[
 B_\ell(j,k)\coloneqq\binom{2m-j-k+\ell-2}{\ell},\qquad
 C_\ell(j,a)\coloneqq\binom{\alpha_j+a-1}{a-\ell}
                  \quad(0\le\ell\le a).
\]
The four exponents in $G_{jk}$ are those of $F_{jk}$ in reverse order.
They sum to $g$, and those on factors involving $u$ sum to $\alpha_j$.
After factoring out $(1-w)^{-g}$, the only factor involving both $x$ and $y$
is $(1-\rho(x+y+xy))^{-(2m-j-k-1)}$. To separate the variables, we use
\[
 1-\rho(x+y+xy)=(1-\rho x)(1-\rho y)-\rho(1+\rho)xy
\]
and expand by the binomial theorem to get
\[
 G_{jk}(1+x,1+y,w)=(1-w)^{-g}
 \sum_{\ell\ge0}B_\ell(j,k)
 \frac{(\rho(1+\rho)xy)^\ell}
 {(1-\rho x)^{\alpha_j+\ell}(1-\rho y)^{\alpha_k+\ell}}.
\]
Put $s\coloneqq a+b$. Extracting $[x^ay^b]$ leaves the factor
$w^{s-\ell}(1-w)^{-g-s}$, so
\begin{equation}\label{eq:moment-value}
 [w^tx^ay^b]G_{jk}(1+x,1+y,w)=
 \sum_{\ell=0}^{\min(a,b)}
 B_\ell(j,k)C_\ell(j,a)C_\ell(k,b)
 \binom{t+g+\ell-1}{g+s-1}.
\end{equation}
The last binomial vanishes for $0\le t<s-\ell$, as required. Substituting
\eqref{eq:moment-value} into~\eqref{eq:moment} thus gives a polynomial in $t$
which agrees with $P(t)$ at every positive integer.

We now compute the linear coefficient. Let $H_n\coloneqq\sum_{i=1}^n 1/i$.
Differentiating products of linear factors gives
\begin{equation}\label{eq:derivative}
 [t]\binom{t+n}{n}=H_n,\qquad
 [t]\binom{t+n-h}{n}=\frac{(-1)^{h-1}}{h\binom nh}
 \quad(1\le h\le n).
\end{equation}
The terms with $a=b=0$ in~\eqref{eq:moment} sum to
\[
 \binom{t+g-1}{g-1}\left(\sum_{j=0}^{S-1}W_j\binom{U_j(t)}d\right)^2.
\]
Only $j=0$ contributes to the constant term inside the square. By
\eqref{eq:derivative}, the linear coefficient of this expression is
\begin{equation}\label{eq:base}
 E\coloneqq H_{g-1}+2\left(rH_d-\sum_{j=1}^{S-1}
 \frac{(r-j)\binom mj}{j\binom dj}\right).
\end{equation}

If $s>0$, then $s-\ell>0$, so the last binomial in~\eqref{eq:moment-value}
vanishes at zero. All other factors can therefore be evaluated at zero.
By~\eqref{eq:derivative} with $h=s-\ell$, the sign of the derivative
is $(-1)^{a+b}(-1)^{\ell+1}$. Put
\[
 M_\ell(j,a)\coloneqq(-1)^a W_j\binom{d-j}{d-a}C_\ell(j,a),\qquad
 T_\ell(s)\coloneqq\frac{(-1)^{\ell+1}}{(s-\ell)\binom{g+s-1}{s-\ell}}
 \quad(s>\ell).
\]
The rows and columns of $B_\ell$ are indexed by $0,\ldots,S-1$.
The matrix $M_\ell$ has the same row indices and columns
$\ell,\ldots,d$. Setting $T_0(0)\coloneqq0$ and summing first over
$j,k$, we obtain
\begin{equation}\label{eq:answer}
 [t]P(t)=E+\sum_{\ell=0}^{d}\sum_{a,b=\ell}^{d}
 (M_\ell^{\mathsf T} B_\ell M_\ell)_{ab}\,T_\ell(a+b).
\end{equation}

It remains to check the sign of~\eqref{eq:answer}. Let
$D\coloneqq\operatorname{lcm}(1,\ldots,1527)$. Since $g+2d-1=1527$,
all denominators in~\eqref{eq:base} and~\eqref{eq:answer} divide $D$.
Indeed, for $0\le c\le n\le1527$, Vandermonde's identity gives
\[
 [t]\binom{t+c}{n}=\sum_{i=1}^n\frac{(-1)^{i-1}}i\binom{c}{n-i}.
\]

\newpage
The following Python code evaluates $D[t]P(t)$ using integer matrices
from \texttt{python-flint}. Here \texttt{H(n)} returns $DH_n$, and
\texttt{Q(n)} checks that $n$ divides $D$ before returning $D/n$.
{\small
\begin{verbatim}
from math import comb as C, lcm
from flint import fmpz_mat as Mat
m, S, r, d, g = 256, 128, 127, 254, 1020
D = lcm(*range(1, g+2*d))
def Q(n):
    q, rem = divmod(D, n)
    if rem:
        raise ArithmeticError
    return q
def H(n):
    return sum(Q(i) for i in range(1, n+1))

N = H(g-1) + 2*(r*H(d) - sum((r-j)*C(m,j)*Q(j*C(d,j))
                              for j in range(1, S)))
J = range(S)
for l in range(d+1):
    A = range(l, d+1)
    B = Mat([[C(2*m-j-k+l-2, l) for k in J] for j in J])
    M = Mat([[(-1)**(j+a)*C(m,j)*C(d-j,d-a)*C(3*m-2*j+a-3,a-l)
              for a in A] for j in J])
    V = (M.transpose()*B*M).tolist()
    T = {s: (-1)**(l+1)*Q((s-l)*C(g+s-1,s-l))
         for s in range(max(1,2*l), 2*d+1)}
    T[0] = 0
    N += sum(row[b-l]*T[a+b] for a,row in zip(A,V) for b in A)
print(-108354*D < 100*N < -108353*D)
\end{verbatim}
}
The final value of \texttt{N} is $D[t]P(t)$. The output is \texttt{True}, as claimed.
\end{proof}

\noindent\emph{Remark.}
One can check the computation without reversing the exponents
in~\eqref{eq:sum}. Taking $[x^d]$ in $(1+x)^U(1-x/(1+x))^p$ gives
\[
 \binom{U-p}{d}=\sum_{a=0}^d(-1)^a\binom pa\binom{U-a}{d-a}.
\]
In~\eqref{eq:base} and~\eqref{eq:answer} this amounts to replacing $r$ by $S$, $\alpha_j$ by $m+2j-2$,
$B_\ell(j,k)$ by $\binom{j+k+\ell-2}{\ell}$ and
$(-1)^a\binom{d-j}{d-a}$ in $M_\ell$ by $\binom{d-j-a}{d-a}$.
Here binomial coefficients with negative upper indices are interpreted
polynomially. The two computations give the same rational number.

\medskip
\noindent\textbf{AI disclaimer.}
Except for minor edits by the author, ChatGPT-6.3 Astra wrote this entire paper in response to a single prompt. The author contributed none of the mathematics and claims no credit for the results.

\microtypesetup{deactivate}

\end{document}